\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor,tikz,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Kloosterman fractions with a moving numerator and balanced products in arithmetic progressions},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}

\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\abs}[1]{\left|#1\right|}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\F}{\mathbb F}

\newcommand{\e}{\mathrm e}
\newcommand{\lcm}{\operatorname{lcm}}

\newcommand{\cA}{\mathcal A}
\newcommand{\cL}{\mathcal L}

\newcommand{\cW}{\mathcal W}
\newcommand{\cR}{\mathcal R}

\newcommand{\cE}{\mathcal E}
\newcommand{\cond}{\operatorname{cond}}

\newcommand{\dist}[1]{\left\|#1\right\|_{\R/\Z}}

\newcommand{\SW}{Siegel--Walfisz}
\begin{document}
\begin{center}
{\LARGE\bfseries Kloosterman fractions with a moving numerator\\[3pt]
and balanced products in arithmetic progressions\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Let $MN=x$ with both factors between $x^{0.49975}$ and
$x^{0.50025}$. For a fixed nonzero residue we prove a
Bombieri--Vinogradov estimate for the products $mn$ up to
moduli $x^{0.50025}$, without a divisor condition on the
modulus. One sequence is divisor-bounded and satisfies a
Siegel--Walfisz condition. The other can be any additive
phase $\exp(2\pi i\xi m)$, uniformly in the real frequency
$\xi$. More generally we allow a divisor-bounded sequence
whose Fourier transform has $L^1$ norm at most $x^{0.0001}$.
For a pure phase, even without the Siegel--Walfisz
hypothesis, at most one explicit rational term survives
up to a power-saving error in the mean.
We also allow a choice of residue and frequency from a short
list, and intervals for the fractional parts of real
multiples of $m$.

The main estimate is a bilinear bound for Kloosterman
fractions with numerator $\lfloor\xi q\rfloor+c$ modulo $q$,
after removing fractions with small reduced denominator.
Amplification leads to a sum along the integer points of
a strip of width one. We translate in a short direction
of a lattice and evaluate a complete moment using the
linearity of the phase in one variable.
For slopes close to a rational we count exact coincidences
of two fractions before applying the Weil bound.
\end{abstract}

\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.15em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\section{Balanced products}\label{sec:products}

What happens to a distribution estimate for products $mn$
when the modulus becomes larger than \emph{both} factors?
At $M=N=\sqrt{x}$ and $q>\sqrt{x}$, the congruence
$mn\equiv a\bmod q$, with $n$ fixed and $m\in(M,2M]$,
has at most one solution if $(a,q)=1$.
We need cancellation between different $n$ even to handle
the constant sequence in $m$. Our starting example is the
weight
\[
             \ind_{n\ {\rm prime}}\,\e(\xi m),
                  \qquad \e(t)=\exp(2\pi i t).
\]
We will keep the frequency $\xi$ arbitrary while we average
over all moduli. The proof uses a sum with an inverse modulo
$q$ in which the numerator moves with $q$.

\subsect{Notation}
Write $r\sim R$ for $R<r\le 2R$, $\e_q(t)=\e(t/q)$ and
$\tau$ for the divisor function. Our two scales are
\begin{equation}\label{eq:band}
   MN=x,\qquad X=\sqrt{x},\qquad
   X^{0.9995}\le M,N\le X^{1.0005}.
\end{equation}
All sequences may be complex. A divisor bound means
$|\alpha_n|\le \tau(n)^B$ for a fixed $B\ge0$, with the
analogous convention for other indices. For $(q,a)=1$ put
\[
    \Delta_q(b;a)=\ind_{b\equiv a\bmod q}
                 -\frac{\ind_{(b,q)=1}}{\varphi(q)}.
\]
We use the following \SW{} condition at scale $N$. For
some fixed $B'$ and for every $C>0$,
\begin{equation}\label{eq:sw}
 \abs{\sum_{\substack{n\sim N\\(n,s)=1}}\alpha_n\Delta_v(n;b)}
   \ll_C \frac{N\tau(s)^{B'}}{(\log N)^C}
        \qquad (s,v\ge1,\ (v,b)=1).
\end{equation}
The interval version requires the same bound after restriction
to any subinterval of $(N,2N]$, keeping $N$ on the right.
The constants in our results may depend on the divisor
bounds and the constants in the stated \SW{} conditions.
The norm of the second factor will be
\begin{equation}\label{eq:fourier}
 \cA(\beta)=\int_0^1\abs{\sum_{m\sim M}\beta_m\,\e(-tm)}\,\dd t.
\end{equation}

\begin{thm}\label{th:fixed}
Assume \eqref{eq:band} and divisor bounds on both sequences.
Suppose one of them satisfies \eqref{eq:sw} at its own scale
and $\cA(\beta)\le x^{0.0001}$. Then for every $A>0$,
uniformly for integers $1\le |a|\le x$,
\begin{equation}\label{eq:fixed}
 \sum_{\substack{q\le x^{0.50025}\\(q,a)=1}}
 \abs{\sum_{n\sim N,\,m\sim M}\alpha_n\beta_m\Delta_q(mn;a)}
                 \ll_A x(\log x)^{-A}.
\end{equation}
\end{thm}

For a phase $\beta_m=\e(\xi m)$ on any subinterval of the
dyad, the geometric sum gives $\cA(\beta)\ll\log(2M)$.
In this example it suffices to assume \eqref{eq:sw} on
$\alpha$. In contrast, the general Parseval bound for
\eqref{eq:fourier} is $M^{1/2+o(1)}$. Our argument does
not give \eqref{eq:fixed} for two arbitrary divisor-bounded
sequences satisfying \eqref{eq:sw}.

\subsect{One possible rational term for a pure phase}
For $D_M(t)=\sum_{m\sim M}\e(tm)$ we can identify the
only frequency at which a local main term may be needed. For real $\xi$ there
is at most one reduced fraction $b/d$ with
\begin{equation}\label{eq:close}
         1\le d\le X^{0.00125},\qquad |d\xi-b|\le X^{0.00125}/M.
\end{equation}
Indeed the separation of two such fractions exceeds twice
the approximation radius for large $X$. With this fraction
put
\begin{equation}\label{eq:localphase}
  L_q(\xi)=\frac1q D_M(\xi-b/d)
       \sum_{\substack{n\sim N\\(n,q)=1}}\alpha_n
            \left(\e_d(ab\bar n)-\frac{\mu(d)}{\varphi(d)}\right)
\end{equation}
when $d\mid q$, and put $L_q(\xi)=0$ if $d\nmid q$ or
no such fraction exists. Here $\bar n$ is the inverse
modulo $d$, $\e_d(t)=\e(t/d)$, and for $d=1$ the
parentheses are zero.

\begin{cor}\label{cor:phase}
Assume \eqref{eq:band} and a divisor bound on $\alpha$.
Uniformly for $1\le |a|\le x$ and $\xi\in\R$,
\begin{align}
 &\sum_{\substack{q\le X^{1.0005}\\(q,a)=1}}
     \abs{\sum_{n\sim N,\,m\sim M}\alpha_n\e(\xi m)
                            \Delta_q(mn;a)-L_q(\xi)}
   \notag\\
 &\qquad\ll x(1+X^{1.0005}/M)X^{-0.00125+o(1)}.                  \label{eq:single}
\end{align}
\end{cor}

There is no \SW{} hypothesis in \eqref{eq:single}.
For example, at $a=1$, $\xi=1/3$ and
$\alpha_n=\ind_{n\equiv1\bmod3}$ the term for $q=3$
is $L_3(1/3)=i\sqrt3\,x/18+O(M+N)$. A term of this size
cannot be absorbed in the error. Away from the approximations
in \eqref{eq:close} the estimate gives a power saving for
every divisor-bounded $\alpha$.

\subsect{A choice for each modulus}
For a list $\cL$ of tuples $(a,\xi_1,\ldots,\xi_j)$ with
$1\le |a|\le x$ and $\xi_i\in\R$, let $\cL_q$ consist of
the entries for which $(q,a)=1$. The list may depend on $x$.
It is common to the moduli. Write $\{t\}$ for a fractional
part and take the supremum of an empty family of nonnegative
errors to be zero.

\begin{thm}\label{th:list}
Assume \eqref{eq:band}, divisor bounds on both sequences
and the interval version of \eqref{eq:sw} on $\alpha$.
Let $j\ge0$ be fixed. Suppose that for some fixed $\eta>0$,
\begin{equation}\label{eq:list}
  |\cL|(1+\cA(\beta))(1+X^{1.0005}/M)\le X^{0.00125-\eta}.
\end{equation}
Then for every $A>0$,
\begin{equation}\label{eq:windows}
 \sum_{q\le x^{0.50025}}
 \sup_{\substack{(a,\xi_1,\ldots,\xi_j)\in\cL_q\\
                 I,J,W_1,\ldots,W_j,y}}
 \abs{\sum_{\substack{m\in I,\ n\in J,\ mn\le y\\
                      \{\xi_i m\}\in W_i\ (1\le i\le j)}}
       \beta_m\alpha_n\Delta_q(mn;a)}
              \ll_{A,j,\eta} x(\log x)^{-A}.
\end{equation}
Here $I,J$ are subintervals of the respective dyads,
$W_i$ are arcs in $\R/\Z$, and $y$ is real. Endpoints
may be included or excluded.
\end{thm}

For example, when $\beta_m=1$ the list may have $x^{0.0001}$
entries throughout the band, or $x^{0.00035}$ entries at
$M=N$. We can also take a single phase as $\beta_m$, or
include in the list a separate twisting frequency $\xi_0$
giving the additional factor $\e(\xi_0 m)$ in
\eqref{eq:windows}. The proof below includes this extension.
The indicator of the primes satisfies the interval condition
by the classical \SW{} theorem for polylogarithmic moduli
\cite[Corollary 5.29]{IK}, by partial summation and taking
differences of prefix sums. Removing prime divisors of $s$ costs
at most $\tau(s)$. For larger moduli use
$O(1+N/v+N/\varphi(v))$, with the threshold chosen after $C$.

\subsect{Removing small conductors}
Let $\cond\chi$ be the conductor of a Dirichlet character
and put
\[
 \Delta_{q,F}(b;a)=\ind_{b\equiv a\bmod q}
   -\frac{1}{\varphi(q)}
      \sum_{\substack{\chi\bmod q\\\cond\chi\le F}}
                  \overline{\chi(a)}\chi(b).
\]
Thus $\Delta_{q,1}=\Delta_q$. A version with a power
saving has no distribution hypothesis on either sequence.

\begin{thm}\label{th:conductor}
Assume \eqref{eq:band} and divisor bounds on both sequences.
Uniformly for $1\le |a|\le x$ and $1\le F\le X^{0.04}$,
\begin{align}
 &\sum_{\substack{q\le X^{1.0005}\\(q,a)=1}}
   \abs{\sum_{n\sim N,\,m\sim M}\alpha_n\beta_m\Delta_{q,F}(mn;a)}
       \notag\\
 &\qquad\ll_{\eps} x\left((1+\cA(\beta))(1+X^{1.0005}/M)
            X^{-0.00125+\eps}+\frac{(\log X)^C}{F}\right)
                 \label{eq:cut}
\end{align}
for every $\eps>0$, with $C$ depending only on the divisor
bounds.
\end{thm}

In particular the bound in \eqref{eq:cut} is
$O_\eps(xX^{-0.00005+\eps})$ for $F=X^{0.001}$ and
$\cA(\beta)\le X^{0.0002}$. The small conductors will be
restored after estimating the large ones.

\section{The numerator selected by a frequency}\label{sec:background}

For $n$ invertible modulo $q$, let $\bar n$ denote its
inverse with modulus indicated by its position, as in
$\e_q(\bar n)$. Divisions in an argument of $\e_q$ are
always modular. Ordinary fractions in an argument of $\e$
are real. For $h\in\Z$ write
\[
                        d_q(h)=q/(q,h).
\]
Throughout the proof an exponent $o(1)$ in a bound with
scale $X$ can be replaced by any fixed $\eps>0$ with an
implied constant depending on $\eps$.

\begin{thm}\label{th:fractions}
Let $X$ be large, and suppose that
\begin{equation}\label{eq:box}
 X^{0.999}\le Q\le X^{1.0005},\qquad
 X^{0.9995}\le N\le X^{1.0005}.
\end{equation}
Let $1\le |a|\le X^2$, $0\le \xi\le1$,
$c\in\Z$ with $|c|\le X^{0.004}$ and
$h(q)=\lfloor \xi q\rfloor+c$.
For any two sequences of modulus at most one,
\begin{equation}\label{eq:fractions}
 \abs{\sum_{\substack{q\sim Q,\ (q,a)=1\\d_q(h(q))>X^{0.00125}}}
       \gamma_q\sum_{\substack{n\sim N\\(n,q)=1}}
       \alpha_n\,\e_q(a h(q)\bar n)}
             \ll NQ X^{-0.00125+o(1)}.
\end{equation}
\end{thm}

We shall work with the more restrictive support
$d_q(h(q))>D_*=X^{0.129}$. This suffices for the theorem.
Indeed the fractions $h(q)/q$ of reduced denominator
at most $D_*$ lie within $(1+|c|)/Q$ of $\xi$ and are
separated, if distinct, by at least $D_*^{-2}$.
They must all equal one rational number. If its reduced
denominator $d$ exceeds $X^{0.00125}$, the number of
multiples of $d$ in the dyad is $O(Q X^{-0.00125})$.
Their contribution is therefore admissible by the
triangle inequality.

For a smooth function $w$ supported in $(0,\infty)$, the
sum of $w(m/M)\e(\xi m)$ in the class $m\equiv a\bar n\bmod q$
has Poisson frequencies $h$ concentrated at
$|h-\xi q|\ll q/M$, up to a rapidly decreasing tail.
Thus, when $M$ and $q$ have the same size, the frequency
at each $q$ is only a bounded distance from a line.
The sharp cutoff in $d_q(h)$ in \eqref{eq:fractions}
separates the case where that line is itself rational
and the phase can be constant. For instance, for $\xi=0$
and $c=0$ every denominator is one. Theorem~\ref{th:conductor}
will use the small denominators, including the rational
frequencies other than zero.

\subsect{The position of the absolute value}
For the unweighted product put $C_Y(q)=\#\{t\sim Y:(t,q)=1\}$,
$\mu_q=C_N(q)/\varphi(q)$ and $U_q=C_M(q)\mu_q$.
Let $P_q$ count the solutions of $mn\equiv a\bmod q$ in
the box. For $q\ge N$,
\begin{equation}\label{eq:loss}
 \sum_{m\sim M}\abs{\sum_{n\sim N}\Delta_q(mn;a)}
   =(1-2\mu_q)(P_q-U_q)+2U_q(1-\mu_q).
\end{equation}
Indeed, every admissible $m$ has either one solution or
none. Completion and the Weil bound give
$P_q-U_q\ll q^{1/2+o(1)}$.
To see this, discard complete blocks of length $q$ in
each variable, which have zero discrepancy. The normalized
Fourier coefficients of each remaining interval at centred
frequencies $h$ are $O((1+|h|)^{-1})$. The zero pair gives
the reference term up to $O(\tau(q))$ by inclusion-exclusion.
For the remaining pairs the complete sums are
$\ll\tau(q)\sqrt q\,(h,k,q)^{1/2}$ by
\cite[Corollary 11.12]{IK}. Summing first over divisors of
$(h,k,q)$, with at least one of $h,k$ nonzero, costs
$q^{o(1)}$ after the factor $\sqrt q$.

For example, take $a=1$, $M=N=X$ and $Q=X^{1.0005}/2$.
The sum of the left side of \eqref{eq:loss} over $q\sim Q$
is asymptotic to $2x(\log 2)/\zeta(2)$, whereas the sum
of $|P_q-U_q|$ saves a power of $x$. Indeed
$C_Y(q)=Y\varphi(q)/q+O(\tau(q))$ and
$\sum_{q\sim Q}\varphi(q)/q^2\to(\log 2)/\zeta(2)$
by M\"obius inversion. The change in the position of one
absolute value already accounts for the loss in this example.

\subsect{Related estimates}
Fouvry and Radziwi\l\l{} \cite[Theorem 1.1]{FRbalance}
give a distribution estimate for real coefficients bounded
by fixed higher divisor functions, with \SW{} on the
longer sequence, in the range
\[
             N^{56/23}x^{-17/23+\eps}\le Q\le Nx^{-\eps}.
\]
It goes beyond $x^{1/2}$ when $N$ is slightly larger than
$x^{1/2}$. The refinement of the lower endpoint stated in
\cite[Theorem 2.2]{WrightII} retains the upper restriction
$Q\le Nx^{-\eps}$. The first inequality of
\cite[Section 3.1]{FRbalance} moves the absolute value to
the position in \eqref{eq:loss}. Our restriction instead
concerns the Fourier norm of one factor. Results for
unbalanced convolutions include \cite{FRunbalanced} and
\cite[Corollary 1.4]{PascadiFractions}.
For the distribution of primes with restrictions on divisors
of the modulus, see Maynard \cite{MayI} and the ranges in
Li \cite[Theorem 1.1]{LiMulti}. In \eqref{eq:fixed} even
the prime moduli are allowed, but the variable distributed
is a product. For primes alone in a fixed class, Karalis
and Cleveland \cite[Theorem 1.1(b)]{KC} report a dyadic
error of order $\pi(x)(\log x)^{-1/2+\eps}$ on a longer
range. The distinction between a fixed logarithmic saving
and the arbitrary saving in \eqref{eq:fixed} matters here.

The rotation windows in Theorem~\ref{th:list} are related
to Beatty sequences. Technau \cite{Technau} studies inverses
along such a sequence at a single prime modulus and imposes
conditions on the slope. Shen \cite[Theorem 4 and Lemma 1]{Shen}
treats a weighted mean square for the parity of modular
inverses over odd moduli. There the Fourier reduction
involves inverses of fixed small integers modulo $q$.

The amplification of Kloosterman fractions goes back to
Duke, Friedlander and Iwaniec \cite{DFIfr}. For the
trilinear problem see Bettin and Chandee \cite{BCfractions}
and Pascadi \cite{PascadiFractions}. Our applications of
Cauchy's inequality follow the grouping described in
\cite[Section 1.3]{PascadiFractions}, including the use of
a residue of $q\ell$ before the first square. Theorem 1.1
there gives a stronger saving for a fixed numerator in its
range. Here the numerator is a function of $q$, even when
the additive shift $c$ is fixed. It remains in the phase
after the second square.

\subsect{How the argument is organized}
Sections~\ref{sec:frequencies}--\ref{sec:cutoffs} deduce
the three distribution theorems from Theorem~\ref{th:fractions}.
The rest of the paper proves that estimate. Its key
one-variable sum has the form
\[
         \sum_{u\in J}^{*}
            \e_P\big((A\lfloor\tau u\rfloor+B)/u\big).
\]
Writing the floor as an extra coordinate gives a strip of
width one. In Section~\ref{sec:strip} we apply Burgess
averaging \cite{BurgessLS} in a reduced basis of the strip.
For an application of this method to multiplicative
characters of forms in several variables, see \cite{PierceXu}.
Here the phase is additive and is a ratio of two linear
forms in the translated coordinates.
The tenfold moment has a direct evaluation in one coordinate.
Sections~\ref{sec:amplifier}--\ref{sec:pairs} produce this
sum, with its extra weights, by reciprocity and amplification.
Section~\ref{sec:directions} treats both the long and the
short directions in the strip. Near a rational slope it is
important to separate the case in which a numerator vanishes
as an integer.

\section{Large additive denominators}\label{sec:frequencies}

We use dyadic intervals $q\sim Q$, allowing a partial
interval at either endpoint. Call an interval critical if
$Q$ satisfies \eqref{eq:box}. To cover the range of moduli
we may start with $Q=X^{0.999}$ and double upwards, then
halve downwards from the same boundary. All upper cutoffs
on $q$ may be inserted in $\gamma_q$ in \eqref{eq:fractions}.

Suppose $(q,a)=1$. If $(n,q)>1$, both terms of
$\Delta_q(mn;a)$ vanish. Otherwise additive orthogonality
gives
\begin{equation}\label{eq:additive}
 \Delta_q(mn;a)=
    \frac1q\sum_{h\bmod q}\e_q(-hm)
       \left(\e_q(ah\bar n)-
                 \frac{\mu(d_q(h))}{\varphi(d_q(h))}\right).
\end{equation}
Indeed, averaging the first exponential in parentheses over
the reduced classes of $a$ gives the normalized Ramanujan
sum. Write $D_*=X^{0.129}$ and let $\Delta^>_q(m,n;a)$
be the part with $d_q(h)>D_*$, set to zero when $(n,q)>1$.

\begin{prop}\label{prop:high}
Assume Theorem~\ref{th:fractions}. On each critical interval
and under \eqref{eq:band}, uniformly for $1\le |a|\le x$,
\begin{align}
  &\sum_{\substack{q\sim Q\\(q,a)=1}}
      \abs{\sum_{m\sim M,\,n\sim N}
                 \beta_m\alpha_n\Delta^>_q(m,n;a)}
       \notag\\
  &\qquad\ll x X^{-0.00125+o(1)}(1+Q/M)\cA(\beta).               \label{eq:high}
\end{align}
Here $\alpha$ has a divisor bound. The only cost for $\beta$
is its norm in \eqref{eq:fourier}.
\end{prop}

\begin{proof}
Extend $\beta$ by zero and fix a smooth, compactly supported
function $w$ on $(0,\infty)$ equal to one on $[1,2]$.
For every $m\in\Z$,
\[
       \beta_m=w(m/M)\int_0^1
                  \Big(\sum_{k\sim M}\beta_k\,\e(-\xi k)\Big)
                  \e(\xi m)\,\dd\xi .
\]
This identity preserves the sharp cutoff. By integration
it suffices to prove \eqref{eq:high} without the factor
$\cA(\beta)$, summing over all $m$ with weight
$w(m/M)\e(\xi m)$ uniformly in $0\le\xi\le1$.

Put an arbitrary coefficient $\gamma_q$ of modulus at most
one outside each discrepancy. With
$\widehat w(y)=\int_{\R}w(t)\e(-ty)\,\dd t$, Poisson summation
gives
\[
  \frac1q\sum_{m\in\Z} w(m/M)\e(\xi m-hm/q)
       =\frac Mq\sum_{j\equiv h\bmod q}\widehat w(M(j/q-\xi)).
\]
After collecting the $h$ in \eqref{eq:additive} put
$j=\lfloor\xi q\rfloor+c$ with $c\in\Z$. For fixed $c$ the
new coefficient of the $q$-sum, including $\gamma_q$, has
modulus at most
\[
     C_K\,\frac MQ
      \left(1+\frac M{2Q}\max(0,|c|-1)\right)^{-K}
\]
for each fixed $K>1$. The sum of these bounds is
$O_K(1+M/Q)$. Since $Q/M\le X^{0.001}$, the sum for
$|c|>X^{0.004}$ is $O(X^{-5})$ by taking $K$ sufficiently
large.

In the remaining terms, apply \eqref{eq:fractions} to
the first term in parentheses in \eqref{eq:additive},
using $|\alpha_n|\le X^{o(1)}$. For the second,
$1/\varphi(d_q(j))\le X^{-0.129+o(1)}$. Together these
bounds give
\[
         \ll NQ(1+M/Q) X^{-0.00125+o(1)}.
\]
Duality in $q$ now gives the assertion.
\end{proof}

\subsect{The same cutoff for smaller moduli}
For $q\le X^{0.999}$ use \eqref{eq:additive} directly.
Insert Fourier inversion on the original $m$-interval.
At frequency $\xi$ the sum in $m$ is $D_M(\xi-h/q)$.
Group $h/q$ by reduced denominator $d>D_*$. For each
fixed $b/d$ the weight from the moduli is at most
\[
             \sum_{\substack{q\le X^{0.999}\\d\mid q}}
                              \frac1q\ll \frac{\log X}{d}.
\]
Distinct reduced fractions in $\R/\Z$ with $R<d\le 2R$
have circular spacing at least $1/(4R^2)$. The geometric
sum bound therefore gives
\begin{equation}\label{eq:spacing}
 \sum_{d\sim R}\sum_{b\bmod d}^{*}|D_M(\xi-b/d)|
                 \ll M+R^2\log(2R).
\end{equation}
Indeed, use the length bound for a closest fraction and
sum reciprocal distances for the rest. Taking absolute
values on $n$, then summing the dyads $R$ and integrating
in $\xi$ gives
\[
    \ll N(M/D_*+X^{0.999})X^{o(1)}\cA(\beta)
\]
for the part $\Delta_q^>$ in these smaller moduli.
Thus \eqref{eq:high} implies the all-moduli bound
\begin{align}
 &\sum_{\substack{q\le X^{1.0005}\\(q,a)=1}}
      \abs{\sum_{m\sim M,\,n\sim N}
                 \beta_m\alpha_n\Delta^>_q(m,n;a)}
 \notag\\
 &\qquad \ll x X^{-0.00125+o(1)}
                (1+X^{1.0005}/M)\cA(\beta).                     \label{eq:allhigh}
\end{align}
Here $X^{0.999}\le X^{1.0005-0.00125}$. This also holds
for arbitrary subfamilies since we sum absolute values.

\subsect{The single rational term}
We now prove Corollary~\ref{cor:phase}. For $d\le D_*$ the spacing
of distinct reduced fractions is at least $D_*^{-2}$.
There is at most one with $\dist{\xi-b/d}\le X^{-1/2}$.
For the remaining fractions the same argument as in
\eqref{eq:spacing} bounds the sum of absolute values by
$O(X^{1/2}+D_*^2\log X)$, before using the weight $1/d$.
After the sum over $n$ and the moduli this is
$O(N X^{1/2+o(1)})$.

Take a representative of the possible closest fraction
with $|\xi-b/d|\le X^{-1/2}$. Its contribution on each
multiple of $d$ is exactly \eqref{eq:localphase}.
The total cost in absolute value is
\[
      \ll x X^{o(1)}
              \min\left(\frac1d,\frac1{M|d\xi-b|}\right),
\]
with the second entry infinite when $d\xi=b$.
It is admissible unless \eqref{eq:close} holds.
Conversely any approximation in \eqref{eq:close}
belongs to the narrow interval just considered.
This proves the corollary by \eqref{eq:allhigh} and
$\cA(\e(\xi\,\cdot))\ll\log(2M)$.

The argument keeps all $n$ until after Poisson summation.
The gain needed for arbitrary coefficients at this point
would have to control the superposition of many frequencies.
The bound \eqref{eq:high} sums their costs in absolute value.

\section{From additive denominators to conductors}\label{sec:conductors}

Let $c_d(y)=\sum_{b\bmod d}^{*}\e_d(by)$, where the star
selects units. We will use the identity
\begin{equation}\label{eq:ram}
          c_d(y)=\sum_{s\mid(d,y)}s\mu(d/s).
\end{equation}
It follows by inclusion-exclusion. The expression with
$d_q(h)=d$ in \eqref{eq:additive}, without $1/q$, is
\begin{equation}\label{eq:piece}
             c_d(a-mn)-\frac{\mu(d)c_d(m)}{\varphi(d)}.
\end{equation}
For $d\mid q$, $(n,q)=1$, it is useful to expand this
as a function of $n$ on the units modulo $d$.

\begin{lem}\label{lem:ram}
For $(an,d)=1$, expression \eqref{eq:piece} equals
\begin{equation}\label{eq:char}
 \sum_{\substack{fl=d,\ (f,l)=1\\ f>1}}
 \frac f{\varphi(f)}\,\frac{\mu(l)c_l(m)}{\varphi(l)}
           \sum_{\chi\bmod f}^{*}\chi(mn)\overline{\chi(a)},
\end{equation}
where in sums of characters the star selects primitive ones.
\end{lem}

\begin{proof}
Expand $c_d(a-mn)$ by \eqref{eq:ram}. For a primitive
character $\chi$ of conductor $f\mid d$, the Fourier
coefficient of each term with $s\mid d$ is zero unless
$f\mid s$ and $(m,s)=1$. Indeed the first condition is
necessary for the character to descend to the units
modulo $s$, and the second for the congruence to have a
solution. The contribution then equals
\[
           \frac{s\mu(d/s)}{\varphi(s)}
                      \chi(m)\overline{\chi(a)}.
\]
If $p\mid f$ and $v_p(d)>v_p(f)$, the choices
$v_p(s)=v_p(d)$ and $v_p(s)=v_p(d)-1$ cancel since
$p^j/\varphi(p^j)$ is constant for $j\ge1$.
Otherwise $d=fl$ with $(f,l)=1$.
The factor belonging to $f$ is $f/\varphi(f)$,
and the remaining local factors give
$\mu(l)c_l(m)/\varphi(l)$. In detail, for $p^\nu\parallel l$
they vanish if $\nu>1$, and for $\nu=1$ are
$-1$ if $p\mid m$ and $1/(p-1)$ otherwise.
The principal character gives exactly the second term
of \eqref{eq:piece} before subtraction.
\end{proof}

\subsect{Completing the small conductors}
Fix $1<f\le F\le X^{0.04}$ with $f\mid q$.
If we include every $l\mid q/f$ coprime to $f$, the weight
of a primitive character in \eqref{eq:char}, including
$1/q$, is
\begin{equation}\label{eq:localprod}
 \frac f{q\varphi(f)}
         \prod_{\substack{p\mid q\\p\nmid f}}
                     \left(1-\frac{c_p(m)}{p-1}\right).
\end{equation}
The factors vanish at $p\mid m$ and equal $p/(p-1)$ otherwise.
Since the character already vanishes at the non-units
modulo $f$, \eqref{eq:localprod} times $\chi(mn)$ and the
restriction $(n,q)=1$ give the character induced modulo
$q$ divided by $\varphi(q)$.

In the part complementary to $\Delta^>_q$ we only have
$l\le D_*/f$. For squarefree $l$, $|c_l(m)|\le(l,m)$
and hence
\[
     \sum_{m\sim M}|\beta_m|\frac{|c_l(m)|}{\varphi(l)}
                    \ll M X^{o(1)}/l .
\]
Indeed $(l,m)\le\sum_{b\mid(l,m)}b$ and there are at most
$2M/b$ multiples of $b$. For fixed $q$ we have $X^{o(1)}$
choices of $f,l$, at most $\varphi(f)$ characters for
each $f$, and $1/l<f/D_*$ for missing terms. The cost of
completion for these conductors is therefore
\begin{equation}\label{eq:compl}
               \ll \frac xq X^{o(1)}F^2/D_*
               \le \frac xq X^{-0.049+o(1)}.
\end{equation}

\subsect{A large sieve bound}
Write $q=fls$ in the remaining terms of \eqref{eq:char},
where $fl\le D_*$ and $f>F$. With $\chi$ primitive
modulo $f$, the two sums to bound are
\begin{equation}\label{eq:BC}
 B_l(\chi)=\sum_{m\sim M}\beta_m\,\frac{c_l(m)}{\varphi(l)}\chi(m),
 \qquad
 C_{ls}(\chi)=\sum_{\substack{n\sim N\\(n,ls)=1}}\alpha_n\chi(n).
\end{equation}
Here and below $C$ in an exponent of $\log X$ may increase
from line to line and depends only on the divisor bounds,
unless a dependence on other fixed parameters is indicated.
The elementary estimate
$\sum_{n\le Y}\tau(n)^B\ll_B Y(\log(2Y))^{O_B(1)}$
follows, for example, by majorizing the power by a fixed
higher divisor function. For fixed $l,s$ and $f\sim R$,
Cauchy's inequality and the multiplicative large sieve
\cite[Theorem 7.13]{IK} give
\begin{align}
  \sum_{f\sim R}\frac f{\varphi(f)}
       \sum_{\chi\bmod f}^{*}|B_l(\chi)C_{ls}(\chi)|
   &\ll \sqrt{M(M+R^2)N(N+R^2)}(\log X)^C. \label{eq:sieve}
\end{align}
We used $|c_l(m)|\le\varphi(l)$. In this application
$R^2\le X^{0.258}\le\min(M,N)$. The factor $1/q\le1/(Rls)$
and the harmonic sums over $l,s$ give
$O(x(\log X)^C/R)$.

Summing over the dyads with $f>F$ costs
$O(x(\log X)^C/F)$, after increasing $C$. Here and in
\eqref{eq:compl} the decomposition by $d$ applies to
every modulus up to $X^{1.0005}$. Combining these bounds
with \eqref{eq:allhigh} proves Theorem~\ref{th:conductor}.

\subsect{Restoring the small conductors}
Take $F=(\log X)^K$ with $K$ large enough in terms of
$A$ and the divisor bounds. For a nonprincipal primitive
$\chi\bmod f$, $f\le F$, condition \eqref{eq:sw} gives
\[
       \abs{\sum_{\substack{n\sim N\\(n,s)=1}}\alpha_n\chi(n)}
               \ll_J N f\tau(s)^{B'}(\log X)^{-J}
\]
by summing over the reduced classes. If \eqref{eq:sw}
holds on $\beta$, we use it on the $m$-sum instead.
For $q=fs$ the remaining conditions of coprimality for
the induced character are exactly those with $s$. We
bound the other factor trivially. Summing with weights
$1/\varphi(q)$ over $s$ and over $f\le F$ and its at most
$f$ characters costs a fixed power of $\log X$ for fixed
$K$. Choosing $J$ sufficiently large and using
\eqref{eq:cut} proves Theorem~\ref{th:fixed}.

\section{Rotations and cutoffs chosen by modulus}\label{sec:cutoffs}

We prove Theorem~\ref{th:list}, including an optional
frequency $\xi_0$ in each list entry for a factor
$\e(\xi_0m)$. First omit $mn\le y$.

\subsect{Replacing a finite rotation by a rational one}
Put $K=\lfloor 2M\rfloor$. For each real $\xi$ the list
$\{\xi m\}$, $0\le m\le K$, has exactly the same ordering,
including ties, as $\{bm/d\}$ for some $1\le d\le 2K$.
To see this, reduce $\xi$ modulo one. A tie between distinct
indices, including a return to zero, requires a rational
of denominator at most $K$. Use that rational if the frequency
is one of them. Otherwise the ordering is constant between
the two consecutive fractions of the Farey sequence of
order $K$ surrounding the frequency. Their mediant suffices.

Consequently any arc selects precisely an interval of
residues $bm\bmod d$, possibly with wraparound, restricted
to the given indices. The empty and full intervals are
allowed. The normalized Fourier coefficients of such an
interval are bounded by $C/(1+|h|)$ at centred frequencies
$h$, independently of the endpoints. The same applies to
$I,J$ with periods one larger than $\lfloor 2M\rfloor$ and
$\lfloor 2N\rfloor$, respectively. For each fixed entry
of $\cL$ this gives a common expansion in additive phases
of $m,n$ with sum of coefficient majorants
$O_j((\log X)^{j+2})$.

Multiplication by an additive phase preserves
\eqref{eq:fourier}, and modulation of $\alpha$ preserves its
divisor bound. For the part $\Delta^>_q$ we may therefore
apply \eqref{eq:allhigh} to each term and sum over the
list. The cost is
\begin{equation}\label{eq:listcost}
     \ll x X^{-0.00125+o(1)}|\cL|\cA(\beta)
                          (1+X^{1.0005}/M).
\end{equation}
This saves a power by \eqref{eq:list}.

\subsect{Allowing a different second coefficient at each modulus}
In the remaining terms we can afford an arbitrary sequence
$\beta_{q,m}$ obeying the given divisor bound for each $q$.
This absorbs all choices on $m$ and avoids paying the list
size in a logarithmic estimate. To see it, first take
$F=(\log X)^K$. Completion in \eqref{eq:compl} is uniform
under this change. For nonprincipal characters of conductor
at most $F$, apply the interval version of \eqref{eq:sw}
directly on $J$, as at the end of Section~\ref{sec:conductors}.
No additive phase has been introduced on $n$ here.

For larger conductors use the common expansion for $J$
alone, at a logarithmic cost, and keep each resulting sequence
in $n$ fixed. For $f\sim R$, $q=fls$ in \eqref{eq:BC}, write
$B_{l,q}$ for the sum with the variable coefficients.
For each $f$, character orthogonality and Cauchy's inequality
in each residue class give
\begin{equation}\label{eq:onef}
   \frac f{\varphi(f)}\sum_{\chi\bmod f}^{*}|B_{l,q}(\chi)|^2
       \le f(1+M/f)\sum_{m\sim M}|\beta_{q,m}|^2
       \ll M^2(\log X)^C
\end{equation}
when $f\le 2M$. Thus the $m$-factor in \eqref{eq:sieve}
can be replaced by $M\sqrt R$ up to logarithms, and
the large sieve still applies on $n$. After the weight
$1/q$ and summation over $l,s$, the cost is $O(x(\log X)^C/\sqrt R)$ because $R^2\le X^{0.258}$.
The same estimate applies at every modulus in the
range, since only $fl\le D_*$ occurs.
In all of these estimates the residue contributes a factor
of modulus at most one. Taking $K$ sufficiently large now
gives every logarithmic saving on rectangles.

\subsect{Cutting off the product}
Partition the $m$-dyad into $K_1=\lceil(\log X)^{C_1}\rceil$
equal intervals. In each, replace $m$ in $mn\le y$ by
its upper endpoint. The remaining set is a union of at
most $K_1$ rectangles with the prescribed windows.
The change is supported on $|mn-y|\le 2x/K_1$.

At $k=mn$ the sum of absolute weights is bounded by
$\tau(k)^{B_1}$ for fixed $B_1$. For $x<k\le4x$,
\begin{equation}\label{eq:shortdiv}
         \tau(k)^{B_1}\ll_{B_1}
          \sum_{\substack{d\mid k\\d\le x^{1/4}}}\tau(d)^{C_2}.
\end{equation}
Indeed, remove the bounded number of prime factors
exceeding $x^{1/8}$, counted with multiplicity. Multiply
the remaining factors in any order, closing a group when
its product first exceeds $x^{1/8}$. The groups have
products at most $x^{1/4}$, and their number is bounded,
including the possible last group. Submultiplicativity
allows us to keep the largest divisor count with an
increased exponent. The divisor one covers an empty list.

In the congruence term $(d,q)=1$ is necessary. Counting
an interval in one class modulo $dq$ gives at fixed $q$
\[
 \ll \sum_{d\le x^{1/4}}\tau(d)^{C_2}
                   \left(\frac{x}{K_1qd}+1\right)
 \ll \left(\frac{x}{K_1 q}+x^{1/4}\right)(\log x)^{C_3}.
\]
For the reference term use \eqref{eq:shortdiv} without
the progression, then sum $1/\varphi(q)$. The total error
is $O((x/K_1+x^{0.75025})(\log x)^{C_4})$. Choose $C_1$
after $A$ and then use the rectangular estimate with a
saving greater than $A+C_1$. This proves \eqref{eq:windows}.

\section{An inverse sum in a strip of width one}\label{sec:strip}

This section supplies the cancellation for the moving
numerator. Suppose $h=\lfloor\theta u\rfloor+c$ with
$c\in\Z$. The sum will be over $u$, but translating $u$
alone changes the floor. We keep the pair $(u,h)$ and
work in the coordinates
\begin{equation}\label{eq:lattice}
                    (u/H,\ h-\theta u).
\end{equation}
The summation domain then lies in a rectangle of bounded
size and the transformed lattice has covolume $1/H$.

\subsect{A complete moment}
For a squarefree $P$ put
$K_P(x,y)=\e_P(y/x)$ if $(x,P)=1$ and zero otherwise.

\begin{lem}\label{lem:ten}
For every $b\bmod P$ and positive integer $S$,
\begin{equation}\label{eq:ten}
 \sum_{x,y\bmod P}\abs{\sum_{s=1}^S K_P(x+s,y+bs)}^{10}
            \ll P^{1+o(1)}(S^{10}+PS^5).
\end{equation}
\end{lem}

\begin{proof}
Fix ten shifts after expanding the moment. The sum over
$y$ vanishes unless all denominators are units and
\begin{equation}\label{eq:poles}
    \sum_{j=1}^5\frac1{x+s_j}
                  -\sum_{j=6}^{10}\frac1{x+s_j}=0\bmod P.
\end{equation}
For $p\mid P$, $p>5$, the rational function over $\F_p$
is identically zero precisely when the two lists of shifts
agree as multisets modulo $p$. This follows by comparing
residues at the simple poles. Otherwise there are at most
nine admissible roots after clearing denominators.
Let $g$ be the product of primes $p>5$ dividing $P$
where the lists agree. By the Chinese remainder theorem
the fixed tuple costs $O(P^{1+o(1)}g)$. The primes at most
five only affect the constant.

Use $g\le\sum_{d\mid g}d$. For given $d\mid P$ that can
occur, first choose the initial five shifts. The other
five are determined modulo $d$ up to
$(5!)^{\omega(d)}$ possibilities, since a different
permutation can occur at each prime. Here $\omega$ counts
distinct prime factors. Thus the number of tuples with
$d\mid g$ is at most $P^{o(1)}S^5(1+S/d)^5$.
For $d\le S$ use $d(1+S/d)^5\ll S^5/d^4$ and for
$d>S$ use $d(1+S/d)^5\ll P$. This gives \eqref{eq:ten}.
\end{proof}

\subsect{Lattice dimensions}
Choose a shortest nonzero vector $(d_0,b_0)$ of $\Z^2$
in the Euclidean norm of \eqref{eq:lattice}. Complete it
to a unimodular basis with the second vector reduced by
integer multiples of the first so that the absolute
projection onto the first direction is at most half the
first length. This is possible since the shortest vector
is primitive. Let $1/U,1/V$ be the two lengths. The angle
has sine at least $\sqrt{3}/2$ by minimality, so
\begin{equation}\label{eq:UV}
           U\ge V,\qquad UV\asymp H,\qquad
           |d_0|\le H/U,\qquad |b_0-\theta d_0|\le 1/U.
\end{equation}
For large $H$ we have $0<|d_0|\ll\sqrt H$, since vectors
with first coordinate zero have length at least one.
All pairs in a bounded rectangle in \eqref{eq:lattice}
have basis coordinates in intervals of lengths $O(U),O(V)$.

\begin{lem}\label{lem:strip}
Let $X^{0.9905}\ll H\le X^{1.0005}$,
$X^{0.96}\ll P\le 2X^{1.0005}$, $P/H\ll X^{0.0025}$
and $V\gg X^{0.1105}$. Suppose $P$ is squarefree,
$1\le T\ll X^{0.0735}$ and $(P,d_0TA)=1$. Let $\rho$ be
of modulus at most one and periodic of period $T$ in
each of its two integer variables. Let $G$ have modulus
at most one and first derivatives $O(X^{0.0055})$
on the rectangle $[1,2]\times[c-1,c]$ enlarged by $1/10$
in all directions.
For any interval $J\subset[H,2H]$, $h(u)=\lfloor\theta u\rfloor+c$,
and integers $A,B$, we have
\begin{align}
 &\sum_{\substack{u\in J\\(u,P)=1}}
 \rho(u,h(u))G(u/H,h(u)-\theta u)
                \e_P((A h(u)+B)/u)
             \ll H X^{-0.01925+o(1)}.                          \label{eq:strip}
\end{align}
\end{lem}

\begin{proof}
Set $R_0=X^{0.195}$, $S=\lfloor X^{0.201}\rfloor$ and let
$\cR$ be the primes $r\sim R_0$ not dividing $P$. There are
$X^{0.195+o(1)}$ of them. Our initial domain $\Omega$
consists of the integer pairs with $u\in J$ and
$c-1<h-\theta u\le c$. Translate both variables by
\begin{equation}\label{eq:translation}
                     Trs(d_0,b_0),\qquad r\in\cR,\quad 1\le s\le S.
\end{equation}
In basis coordinates this changes the first coordinate
only. By convexity each section in that direction is an
interval. The symmetric difference has $O(VTR_0 S)$ points
for each translation. The periodic weight is unchanged
and the distance moved in \eqref{eq:lattice} is
\[
  \ll TR_0 S/U\ll X^{0.0735+0.195+0.201-0.49525}=X^{-0.02575}.
\]
Thus we can keep $G$ at the initial point, with total error
$O(H X^{-0.02025})$, including the change of domain.
In doing so the translated kernel is evaluated on pairs
of integers, even across a boundary of $\Omega$.

Define residues
\begin{equation}\label{eq:xy}
 x=\frac{u}{Trd_0},\qquad y=\frac{Ah+B}{Trd_0},\qquad
 b=\frac{A b_0}{d_0}\pmod P.
\end{equation}
The translated kernel, extended by zero at non-units,
is $K_P(x+s,y+bs)$. Let $\nu(x,y)$ count the triples
$(u,h,r)\in\Omega\times\cR$ with the indicated image.
After averaging the translates, the remaining sum has
absolute value at most
\[
  \frac1{|\cR|S}\sum_{x,y\bmod P}\nu(x,y)
                \abs{\sum_{s=1}^S K_P(x+s,y+bs)}.
\]

We have $\sum\nu\ll HR_0$. To bound $\sum\nu^2$, two images
can agree only if
\[
       r'u-ru'\equiv0,\qquad r'h-rh'\equiv(r-r')B/A \pmod P.
\]
The change to basis coordinates is unimodular over $\Z$.
For fixed $r,r'$ the condition in each coordinate $j$
therefore takes the form $r' j-rj'\equiv C(r,r')\bmod P$.
For $r=r'$ there are $O(H)$ pairs for each $r$,
since $U\ll H X^{-0.1105}\ll X^{0.89}<P$.
For distinct primes and a coordinate in an interval
of length $O(Z)$, the number of pairs is
\[
                    \ll(1+R_0Z/P)(1+Z/R_0).
\]
The first factor counts the possible integer values of the
left side, even for an interval far from zero. The second
follows by solving each linear equation using $(r,r')=1$.
Since $R_0\le U$ and $R_0V=o(P)$, we get
\begin{align}
   \sum\nu^2
   &\ll HR_0+R_0^2(1+R_0 U/P)(U/R_0)(1+V/R_0),\notag\\
   \frac{P}{H^2 R_0^2}\sum\nu^2
   &\ll \frac{P}{H R_0}+\frac1{V^2}.                              \label{eq:energy}
\end{align}
Indeed, after normalization the contribution of the
second term in the first line is
\[
      \ll \left(\frac{P}{HR_0}+\frac1V\right)
                              \left(\frac1V+\frac1{R_0}\right).
\]
Here $1/(R_0V)\ll P/(HR_0)$ since $U<P$.

By H\"older's inequality, Lemma~\ref{lem:ten} and $S^5>P$,
the average is bounded by
\[
  \frac{(\sum\nu)^{8/10}(\sum\nu^2)^{1/10}
               (P^{1+o(1)}S^{10})^{1/10}}{|\cR|S}
  \ll H X^{o(1)}
       \left(\frac{P}{HR_0}+\frac1{V^2}\right)^{1/10}.
\]
The two terms in parentheses are $O(X^{-0.1925})$ and
$O(X^{-0.221})$. Together with the translation error this
proves \eqref{eq:strip}.
\end{proof}

\section{Amplification before the first square}\label{sec:amplifier}

We begin the proof of Theorem~\ref{th:fractions}. Keep
\eqref{eq:box} and its other hypotheses throughout.
As explained after \eqref{eq:fractions}, it suffices to
work with $d_q(h(q))>D_*=X^{0.129}$ until the last step.
Let
\[
 L=X^{0.005},\qquad q_*=\prod_{\substack{p^\nu\parallel q\\
                                      \nu\ge2}}p^\nu.
\]
We may discard $q_*>X^{0.0025}$ at cost
$O(NQ X^{-0.00125})$. Indeed the number of powerful
integers up to $Y$ is $O(\sqrt Y)$ by their representation
as $s^2t^3$ with $t$ squarefree. Sum reciprocals over
dyadic blocks above $X^{0.0025}$ and count multiples.
Put the remaining support restrictions on $q$ into
$\gamma_q$, including $(q,a)=1$ and $d_q(h(q))>D_*$.

\subsect{The first square}
For each $n$ average over primes $\ell\sim L$ coprime to
$n$. Their number is $L^{1+o(1)}$ uniformly. Group the
terms by $q\ell\bmod n$ before applying Cauchy's inequality
in $n$ and that residue. The square of the remaining sum
in \eqref{eq:fractions} is bounded by
\begin{align}
 &X^{o(1)}N^2 L^{-2}\cW,\notag\\
 &\cW=\sum_{n\sim N}\sum_{b\bmod n}
  \abs{\sum_{\substack{q\sim Q,\,\ell\sim L\ \mathrm{prime}\\
                 (q\ell,n)=1,\ q\ell\equiv b\bmod n}}
                \gamma_q\,\e_q(a h(q)\bar n)}^2.                 \label{eq:first}
\end{align}
It suffices to show
\begin{equation}\label{eq:goal}
                       \cW\ll Q^2 L^{3/2} X^{o(1)}.
\end{equation}
The contribution with $q_1\ell_1=q_2\ell_2$ is at most
$NQL X^{o(1)}$ by the divisor bound. This is
$\ll Q^2 L^{1.3}X^{o(1)}$ since $N/Q\le X^{0.0015}$.
Given the other four variables off this diagonal, $n$
has $X^{o(1)}$ choices as a divisor of a nonzero difference.
We can thus discard $\ell_1=\ell_2$ or
$(q_1q_2,\ell_1\ell_2)>1$ at cost $O(Q^2 L X^{o(1)})$.
For the latter condition, each prescribed divisibility
$\ell_i\mid q_j$ leaves $O(Q/L)$ choices for $q_j$.

\subsect{Shared primes}
Write $g=(q_1,q_2)$ and $q_i=v_i u_i$, where $v_i$
contains the full prime powers in $q_i$ at primes dividing
$g$. In particular
\[
    (u_1,u_2)=(u_1u_2,v_1v_2)=1,\quad
    (v_1,v_2)=g,\quad v'_i=v_i/g,\quad w=v_1v_2/g.
\]
The two $v_i$ have the same prime support. If $g=1$
they both equal one. Since $(n,g)=1$, there is a nonzero
signed integer $r$ with
\begin{equation}\label{eq:relation}
             v'_1u_1\ell_1-v'_2u_2\ell_2=r n,\qquad
             g|r|\ll LQ/N.
\end{equation}
The two terms on the left are coprime. As a result,
\begin{equation}\label{eq:copr}
              (rn,v'_1v'_2u_1u_2\ell_1\ell_2)=1.
\end{equation}
The original condition $(n,v_1v_2)=1$ is retained separately.
In particular we do not need $(r,g)=1$.

We have $v_i/g\le q_{i,*}\le X^{0.0025}$. Indeed a prime
contributing to $v_i/g$ has higher valuation in $q_i$ than
in the other modulus, and this higher valuation is at
least two. Thus
\begin{equation}\label{eq:sizes}
 \begin{gathered}
   g,\ |r|\ll X^{0.006},\qquad v_i\ll X^{0.0085},\qquad
   w\ll X^{0.011},\\
   Y_i=Q/v_i,\qquad X^{0.9905}\ll Y_i\le X^{1.0005},\qquad
   Y_2/Y_1\le X^{0.0025}.
 \end{gathered}
\end{equation}
The last inequality uses the common $g$. We fix $v_1,v_2$
and sum over $u_i\sim Y_i$.

The grouping in \eqref{eq:first} introduced two primes and
one quotient $r$. Once $u_1,u_2$ are fixed we call
$t=(\ell_1,\ell_2,r)$ a label. The next step puts the
dependence of the phase on $u_1$ into a form where we can
sum over this variable after removing the two coefficients
$\gamma_{q_i}$.

\section{Reciprocity with a real factor}\label{sec:reciprocity}

Set $h_i=h(q_i)$. The phase in \eqref{eq:first} after
expansion is
\begin{equation}\label{eq:original}
              \e_{q_1}(a h_1\bar n)\e_{q_2}(-a h_2\bar n).
\end{equation}
For $v_1=v_2=1$ the first congruence in
\eqref{eq:relation} gives $rn\equiv-u_2\ell_2\bmod u_1$.
Thus the first factor contains the inverse of $u_2\ell_2$
modulo $u_1$. Reciprocity moves this inverse to modulus
$u_2\ell_2$, where the $u_2$ part can be combined with
the second factor. We perform this calculation with
the shared primes included.

\subsect{The two signs}
The Chinese remainder theorem splits \eqref{eq:original}
into
\begin{align*}
 &\e_{v_1}(a h_1/(u_1 n))\,\e_{v_2}(-a h_2/(u_2 n))\\
 &\qquad{}\cdot
 \e_{u_1}(-a h_1r/(w u_2\ell_2))\,
 \e_{u_2}(-a h_2r/(w u_1\ell_1)).
\end{align*}
Factors of modulus one are understood to be one. Here
$v_1v'_2=v_2v'_1=w$, and the two signs on the second line
are both negative by \eqref{eq:relation}. For coprime
positive integers $u,p$ the identity
$\bar p/u+\bar u/p\equiv1/(up)\bmod1$ follows on multiplying
by $up$. Use it with $u=u_1$, $p=w u_2\ell_2$.
Since $(w\ell_2,u_2)=1$, another Chinese remainder
decomposition gives the exact product
\begin{align}
  &\rho_t\,
     \e_{u_2}\left(\frac{a r}{w u_1}
                  \left(\frac{h_1}{\ell_2}
                          -\frac{h_2}{\ell_1}\right)\right)
     \e\left(-\frac{a h_1 r}{w u_1u_2\ell_2}\right),
                                                          \label{eq:split}\\
  &\rho_t=\e_{v_1}(a h_1/(u_1 n))\,
          \e_{v_2}(-a h_2/(u_2 n))\,
          \e_{w\ell_2}(a h_1 r/(u_1u_2)).                    \notag
\end{align}
The last factor of \eqref{eq:split} has an ordinary real
argument. For $|a|$ close to $X^2$ its replacement by one
is unjustified. We keep it in the second square.

\subsect{The second square}
Let $F_t(u_1,u_2)$ be \eqref{eq:split} under the following
conditions, and zero otherwise. The primes $\ell_i\sim L$
are distinct, $r$ satisfies the size condition in
\eqref{eq:relation}, and
\[
       (u_1,u_2)=(u_1u_2,v_1v_2)=(q_1q_2,\ell_1\ell_2)=1.
\]
Equation \eqref{eq:relation} must give an integer $n\sim N$
coprime to $v_1v_2$. The other coprimalities in
\eqref{eq:copr} then follow. Here $q_i=v_i u_i$.
The support restrictions in $\gamma_{q_i}$ do not enter
$F_t$. Cauchy's inequality over $u_1,u_2$ bounds the
remaining contribution to $\cW$ at fixed $v_1,v_2$ by
\begin{align}
    &\ll (Y_1Y_2)^{1/2}\cE^{1/2},\notag\\
    &\cE=\sum_{u_1\sim Y_1,\,u_2\sim Y_2}^{\dagger}
                          \abs{\sum_t F_t(u_1,u_2)}^2.              \label{eq:second}
\end{align}
The dagger retains $(q_2,a)=1$, $q_{2,*}\le X^{0.0025}$
and $d_{q_2}(h_2)>D_*$. We have enlarged the nonnegative
sum by dropping the corresponding restrictions on $q_1$.
We need
\begin{equation}\label{eq:Egoal}
                  \cE\ll Y_1Y_2 X^{0.015+o(1)}.
\end{equation}
Indeed, $X^{0.015}=L^3$ and
$\sum_{v_1,v_2\ll X^{0.0085}}Y_1Y_2\ll Q^2(\log X)^2$.

\section{Two labels and the remaining modulus}\label{sec:pairs}

Use $t'=(\ell'_1,\ell'_2,r')$ for the second copy of the
label, with associated integer $n'$. All primes here have
size $L$, and $|r|,|r'|\ll X^{0.006}$.
Thus there are $O(X^{0.032})$ pairs $t,t'$.
By \eqref{eq:Egoal} a saving of $X^{0.017}$ suffices.

\subsect{A coincidence}
If $r/\ell_2=r'/\ell'_2$ in $\Q$, then
$r=r'$ and $\ell_2=\ell'_2$ by \eqref{eq:copr}.
Given $\ell_1,\ell'_1,\ell_2,r,u_2$, condition
\eqref{eq:relation} fixes $u_1$ modulo $|r|$ because
$(r,v'_1\ell_1)=1$. Summing $O(Y_1/|r|)$ over the possible
$r$ gives a total for these pairs of
$O(Y_1Y_2 L^3\log X)$, as required.

In the rest, set
\begin{equation}\label{eq:Z}
 \begin{split}
 A_0&=r\ell'_2-r'\ell_2\ne0,\\
 Z_1&=\frac{a}{w}\left(\frac r{\ell_2}-\frac {r'}{\ell'_2}\right),
 \qquad
 Z_2=\frac{a}{w}\left(\frac {r'}{\ell'_1}-\frac r{\ell_1}\right).
 \end{split}
\end{equation}
The part of $F_t\overline{F_{t'}}$ from modulus $u_2$ is
$\e_{u_2}((Z_1h_1+Z_2h_2)/u_1)$, with the rationals
in \eqref{eq:Z} reduced modulo $u_2$.

\subsect{A divisor independent of \(u_2\)}
We distinguish whether there exists a reduced fraction $b/D$
such that
\begin{equation}\label{eq:approx}
              1\le D\le X^{0.129},\qquad |D\xi-b|\le X^{-0.88}.
\end{equation}
If so, choose one and put $d_0=D$. Otherwise let $d_0$
be the first coordinate in \eqref{eq:UV} for
\[
                       H=Y_1,\qquad \theta=v_1\xi .
\]
In each case $d_0\ne0$ has size at most a fixed power of
$X$ and is independent of $u_2$. Discard the $u_2$ with
$(u_2,d_0)>X^{0.017}$. Counting multiples of the divisors
of $d_0$ gives at most $Y_2 X^{-0.017+o(1)}$ such integers.
The trivial estimate per label pair suffices for them.

Write $u_2=EP$, putting into $E$ the powerful part of
$u_2$ and the remaining primes of $u_2$ dividing $A_0 d_0$.
Then $(E,P)=1$, $P$ is squarefree, and
\begin{equation}\label{eq:EP}
      E\ll X^{0.0305},\qquad
      X^{0.96}\ll P\le 2X^{1.0005},\qquad
      P/H\le 2X^{0.0025}.
\end{equation}
Indeed, $0<|A_0|\ll X^{0.011}$, and the powerful part is
at most $X^{0.0025}$. The factor $a$ is coprime to $u_2$
by the dagger in \eqref{eq:second}. On the support, $u_2$
is also coprime to $w$, $rr'$ and all four primes.
In particular $Z_1$ is a unit modulo $P$.

\subsect{The sum over \(u_1\)}
Fix $u_2,t,t'$. Apart from a constant phase the remaining
sum is
\begin{align}
  \sum_{\substack{u_1\in J\\(u_1,P)=1}}\rho(u_1,h_1)
       G(u_1/H,h_1-\theta u_1)
       \e_P\left(\frac{Z_1 h_1+Z_2 h_2}{E u_1}\right),            \label{eq:remain}
\end{align}
where $H=Y_1,\theta=v_1\xi$ in both cases.
Here $J\subset[H,2H]$ is obtained by intersecting the
interval for $u_1$ with $n,n'\sim N$ in
\eqref{eq:relation}. The function $\rho$ is bounded by one
and has a period in both variables given by
\begin{equation}\label{eq:period}
      T=w|rr'|\ell_1\ell'_1\ell_2\ell'_2 E
             \ll X^{0.0735},\qquad (P,T)=1.
\end{equation}
To verify this, $n$ must be integral and known modulo
$w=\lcm(v_1,v_2)$, which requires $u_1$ modulo $w|r|$.
The same applies with $r'$. The two small phases
$\rho_t,\rho_{t'}$ in \eqref{eq:split} then use only
$u_1,h_1\bmod T$. Include in $\rho$ the component modulo
$E$ of the large phase, and all remaining coprimality
conditions except $(u_1,P)=1$. These use only the factors
in \eqref{eq:period}. The exponent there is
$0.011+0.012+0.020+0.0305$.

Finally the product of the two real phases in
\eqref{eq:split} contributes, up to a constant,
\begin{equation}\label{eq:G}
     G(t_0,s)=\e(C s/t_0),\qquad
     C=\frac{a}{H w u_2}
               \left(\frac{r'}{\ell'_2}-\frac r{\ell_2}\right).
\end{equation}
In fact $h_1/u_1=\theta+(h_1-\theta u_1)/u_1$.
Since $H w u_2\asymp Q^2/g$ and $g|r|,g|r'|\ll LQ/N$,
we have $|C|\ll |a|/(QN)\le X^{0.0015}$. As
$|c|\le X^{0.004}$, the first derivatives of $G$ are
$O(X^{0.0055})$ on the enlarged rectangle of
Lemma~\ref{lem:strip}. This completes the verification
of \eqref{eq:remain}.

\section{The two ranges of slopes}\label{sec:directions}

\subsect{No approximation as in \eqref{eq:approx}}
Apply \eqref{eq:UV} at the scale $H=Y_1$ with
$\theta=v_1\xi$. We claim that
\[
       U\le\max(H X^{-0.12},X^{0.88}),\qquad
       V\gg X^{0.1105}.
\]
Indeed, if $U$ exceeded both quantities, then
$0<|d_0|\le X^{0.12}$ and
$\dist{d_0v_1\xi}\le X^{-0.88}$.
Since $|d_0|v_1\ll X^{0.1285}$, reduction to lowest terms
would give \eqref{eq:approx} for large $X$.
The bound for $V$ follows from $UV\asymp H$ and
$H\gg X^{0.9905}$.

All conditions of Lemma~\ref{lem:strip} are now satisfied,
using \eqref{eq:EP}--\eqref{eq:G} with $A=Z_1/E$ and
$B=Z_2h_2/E$ taken modulo $P$. The contribution from
these pairs to \eqref{eq:second} is
\[
      \ll Y_1 Y_2 X^{0.032-0.01925+o(1)},
\]
which is sufficient for \eqref{eq:Egoal}.

\subsect{A rational approximation}
Take $b/D$ as in \eqref{eq:approx} and set
\begin{equation}\label{eq:k}
                k_i=D h_i-bq_i.
\end{equation}
We have $|k_i|\ll X^{0.139}$ by \eqref{eq:approx} and
the bound on $c$. We have $k_2\ne0$ since otherwise
$d_{q_2}(h_2)=D\le D_*$, excluded in \eqref{eq:second}.
No analogous condition on $k_1$ is needed.
Since $P\mid q_2$, $q_1=v_1u_1$ and $(D,P)=1$, the
last exponential of \eqref{eq:remain} becomes, up to a
constant of modulus one,
\begin{equation}\label{eq:linear}
           \e_P\left(\frac{Z_1 k_1+Z_2 k_2}{D E u_1}\right).
\end{equation}

First consider the terms for which $Z_1 k_1+Z_2 k_2$
is nonzero in $\Q$. Fixing $k_1$ amounts to imposing
\[
     k_1\equiv -b v_1u_1\bmod D,\qquad
     D(c-1)< k_1-(D\xi-b)v_1u_1\le Dc.
\]
Thus we get an interval and a congruence, and
$h_1=(b v_1u_1+k_1)/D$. The weight $\rho$ is constant
on each admissible class modulo $DT$. The two coordinates
of $G$ are affine in $u_1$, each varying by at most one
over the interval. Partial summation costs $O(X^{0.0055})$.

After extracting the unit $a$ and clearing the denominators
$w\ell_1\ell'_1\ell_2\ell'_2$ in \eqref{eq:Z}, the numerator
of $(Z_1 k_1+Z_2 k_2)/a$ is a nonzero integer of size at most
\[
                 O(X^{0.139+0.006+0.015})=O(X^{0.16}).
\]
The gcd of the coefficient of $\bar u_1$ in \eqref{eq:linear}
with $P$ is therefore $O(X^{0.16})$. Since $(DT,P)=1$,
completion in each class modulo $DT$ gives, before partial
summation, the uniform bound
\begin{equation}\label{eq:weil}
        \ll X^{0.08+o(1)}(\sqrt P+H/\sqrt P)
        \ll X^{0.6005+o(1)}.
\end{equation}
For clarity, split the progression into blocks of $P$
terms and a remainder. Complete the remainder by Fourier
expansion of an interval, with normalized coefficient sum
$O(\log(2P))$. Changing variables by the invertible step
$DT$ gives Kloosterman sums bounded by
$\tau(P)\sqrt P$ times the square root of the common
gcd of the two frequencies with $P$ \cite[Corollary 11.12]{IK}.
This proves \eqref{eq:weil}, including the zero frequency.

The cost of all nonzero numerators in \eqref{eq:remain}
is now at most
\[
 X^{0.139+0.129+0.0735+0.0055+0.6005+o(1)}
                  = X^{0.9475+o(1)}.
\]
This includes the choices of $k_1$ and the classes modulo
$DT$. Since $Y_1\gg X^{0.9905}$, the saving exceeds that
required for the $O(X^{0.032})$ pairs.

\subsect{Exact cancellation in the numerator}
For the terms left over, fix $u_1,u_2$ before counting
labels. The integers $k_1,k_2$ are then fixed. The equality
in $\Q$ to be considered is
\begin{equation}\label{eq:equal}
       r\left(\frac{k_1}{\ell_2}-\frac{k_2}{\ell_1}\right)
              =r'\left(\frac{k_1}{\ell'_2}
                                -\frac{k_2}{\ell'_1}\right).
\end{equation}
For each pair of primes, $r$ has $X^{o(1)}$ choices by
\eqref{eq:relation} and the nonzero difference there.
If $\ell_1\mid k_2$, there are only $X^{o(1)}$ possible
$\ell_1$ because $k_2\ne0$. This gives at most
$L^3 X^{o(1)}$ pairs of labels. Otherwise $\ell_1$ occurs
in the reduced denominator on the left of \eqref{eq:equal}
by \eqref{eq:copr} and $\ell_1\ne\ell_2$. Hence
$\ell_1=\ell'_1$ or $\ell_1=\ell'_2$. Again there are
at most $L^3 X^{o(1)}$ pairs. This also covers $k_1=0$.

We have proved \eqref{eq:Egoal} in both cases. Inserting
it into \eqref{eq:second} and summing over $v_1,v_2$
gives \eqref{eq:goal}. By \eqref{eq:first} the resulting
bound is $NQ L^{-1/4}X^{o(1)}$, the same power saving
as in the initial removal of $q_*>X^{0.0025}$. This proves
\eqref{eq:fractions} with the working cutoff $D_*$.
The spacing argument of Section~\ref{sec:background} gives
the stated cutoff and completes Theorem~\ref{th:fractions}.

\subsect{The saving at the centre}
At $M=N=X$ the loss $1+Q/M$ in Proposition~\ref{prop:high}
is at most $1+X^{0.0005}$. For a single phase, the first
term on the right in Theorem~\ref{th:conductor} is then
$O_\eps(x X^{-0.00075+\eps})$. The following accounting
explains the exponents. Each entry is in units of
$10^{-5}$ in the exponent of $X$, omitting $o(1)$.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Estimate & Exponent\\
\midrule
Number of pairs of labels & $3200$\\
Permitted cost in \eqref{eq:Egoal} after division by $Y_1Y_2$ & $1500$\\
Saving needed per pair on average & $1700$\\
Saving from the strip moment & $1925$\\
Saving in the translation error with the real weight & $2025$\\
Saving after both squares & $125$\\
Maximum loss from Poisson summation at the centre & $50$\\
\bottomrule
\end{tabular}
\end{center}
The last loss increases to $100$ at the short end for
$M$ in \eqref{eq:band}. This leaves $25$ units for the
Fourier norm and the size of the list, with a fixed
positive margin needed in \eqref{eq:list}.

\subsect{Where a further estimate would enter}
For two general divisor-bounded coefficients, the parts
controlled by \eqref{eq:compl} and \eqref{eq:sieve} still
admit the same bounds. The unresolved part of this approach
is the estimate for the large additive denominators. The
line in the strip argument depends on a single value of
$\xi$. The saving proved here is insufficient to integrate
against the absolute value of a general Fourier transform
of length $M$.

\subsect{Acknowledgement}
I thank Runbo Li for suggesting that I study balanced bilinear
sums in a fixed residue class beyond the square-root level,
without restrictions on the factorization of the modulus.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with the
mathematical arguments, writing, literature searches, code
and internal reviews. The supplement
\texttt{MovingNumerator.lean} checks the two signs in
the phase transformation of Section~\ref{sec:reciprocity}
with inverse witnesses, a divisibility implication used
in \eqref{eq:equal}, and selected inequalities between
rational exponents. Finite tests checked the phase identity, the character
expansion and its completion, the ordering of finite rotations,
uniqueness in rational approximation and the root count
for nonmatching shifts. These checks do
not establish the analytic estimates. The proofs are proposed
arguments. No part is claimed to have been verified and
understood by a human.

\end{document}